\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,top=.92in,bottom=.93in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Benjamin Kammari},pdftitle={The Baby Remeslennikov Conjecture},pdfsubject={Fox derivatives and projectivity of profinite groups},pdfkeywords={free groups, Fox derivatives, projective profinite groups}}
\newenvironment{facts}[1]{\begin{list}{}{\usecounter{enumi}\setlength{\leftmargin}{3.7em}\setlength{\labelwidth}{3.2em}\setlength{\itemsep}{.12em}\setlength{\topsep}{.3em}}\renewcommand{\theenumi}{#1\arabic{enumi}}\renewcommand{\makelabel}[1]{\hfil(\theenumi)}}{\end{list}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Zh}{\widehat{\mathbb{Z}}}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fpb}{\overline{\mathbb{F}}_p}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Fh}{\widehat{F}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\nc}[1]{\langle\!\langle #1 \rangle\!\rangle}
\newcommand{\cd}{\operatorname{cd}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\lead}{\operatorname{lead}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Lines}{\mathcal{L}}

\title{The Baby Remeslennikov Conjecture}
\author{Benjamin Kammari}
\date{}

\begin{document}
\begin{center}
\makeatletter{\LARGE\bfseries \@title\par}\makeatother
\vspace{.45em}
{\large Fox derivatives and projective profinite quotients\par}
\makeatletter\ifx\@author\@empty\else\medskip{\normalsize\@author\par}\fi\makeatother
\end{center}
\begin{abstract}
Let $F$ be a free group of finite rank. Killing the $P$-component of an element $a$ in the profinite completion of $F$ gives a quotient $G(a,P)$. For every nonempty proper set $P$ of primes, we characterize the elements for which this quotient is projective. Apart from the identity, they are exactly the powers of primitive elements whose exponents are units at every prime in $P$. The proof constructs a finite representation in characteristic $p\in P$ in which the Fox derivatives have a common left null vector and $a$ has order a power of a prescribed prime $\ell\notin P$. To construct it, we identify the periodic vectors of a module on the Cayley tree and vary the remaining eigenvalues in a family of matrix representations.
\end{abstract}

\section{The classification}\label{sec:intro}

A primitive element of a free group belongs to a free basis and can serve as one of the group's coordinates. Suppose we impose a relation on just the $P$-part of one such coordinate. The other basis elements still generate a free profinite factor. Jaikin-Zapirain, Souza and Zalesski ask whether projectivity of the resulting quotient lets us recognize a primitive element in the original free group~\cite[Conjecture~1]{JSZ}.

Write $\Fh$ for the profinite completion of $F$. For $a\ne1$, the closure of $\langle a\rangle$ in $\Fh$ is a copy of $\Zh$, with $a$ corresponding to $1$. Given a set of primes $P$, put
\[
  \Z_P=\prod_{q\in P}\Z_q,\qquad
  \Zh=\Z_P\times\Z_{P'},\qquad
  G(a,P)=\Fh/\nc{a^P}.
\]
Here $P'$ is the complementary set of primes, $a^P$ corresponds to $(1,0)$ in this decomposition, and the double brackets in a profinite group denote closed normal generation. Set $1^P=1$. In a finite quotient, killing $a^P$ means exactly that the image of $a$ has order divisible only by primes outside $P$.

\begin{maintheorem}[Classification]\label{thm:main}
Let $F$ be free of finite rank and $P$ a nonempty proper set of primes. Then $G(a,P)$ is projective if and only if $a=1$ or
\[
       a=u^k,\qquad u\text{ primitive in }F,\qquad
       k\ge1,\qquad p\nmid k\text{ for every }p\in P .
\]
\end{maintheorem}

\begin{maincorollary}[Baby Remeslennikov conjecture]\label{cor:baby}
For a nontrivial element $a$ which is not a proper power and a nonempty proper set $P$, the quotient $G(a,P)$ is projective if and only if $a$ is primitive.
\end{maincorollary}

For instance, take $F=\langle x,y\rangle$ and $P=\{2\}$. Killing the $2$-part of $x^3$ has exactly the same effect as killing the $2$-part of $x$, because $3$ is a unit in $\Z_2$. Killing the $2$-part of $x^2$ leaves an element of order two. These examples explain the exponent condition in Theorem~\ref{thm:main}. When $P$ is empty, the relation disappears for every $a$.

The original formulation compares primitivity, a free profinite product decomposition with the image of $\langle a\rangle$ as a factor, and projectivity~\cite[\S3]{JSZ}. For nontrivial $a$, malnormality of $\langle a\rangle$ is equivalent to $a$ having no proper root. Corollary~\ref{cor:baby} gives the converse implication in this setting. A related criterion of Ng uses the profinite completions of the discrete quotients by $a^n$ for all sufficiently large $n$~\cite[Corollary~2]{Ng}.

\subsection*{How a finite representation detects the obstruction}
Choose $p\in P$ and $\ell\notin P$. The primes have separate jobs. Characteristic $p$ detects a nonzero second cohomology class, which rules out projectivity. An $\ell$-power order lets the representation survive a relation $a^N=1$ with $N$ prime to every prime in $P$.

Fix a basis $B$. Each Fox derivative $D_g=\partial a/\partial g$ records, with signs, the places where the word $a$ traverses a $g$-edge. A \emph{Fox-null row} is a nonzero row $v$ satisfying $v\rho(D_g)=0$ for every $g\in B$. Fox's fundamental formula then gives $v\rho(a)=v$. The challenge is to control the order of the entire matrix $\rho(a)$ while retaining that row.

\begin{maintheorem}[Fox witnesses]\label{thm:witness}
Let $F$ be free with basis $B$ of finite rank $d\ge 2$. Let $a\in F$ be cyclically reduced, not primitive and not a proper power, with nonzero exponent-sum vector. Then for every pair of distinct primes $p\ne\ell$ there are a finite field $\Fq$ of characteristic $p$, a representation $\rho\colon F\to \mathrm{GL}_N(\Fq)$ and a nonzero row $v\in\Fq^N$ such that
\[
v\rho(D_g)=0\quad(g\in B),\qquad \rho(a)^{\ell^j}=I\ \text{ for some } j\ge 0.
\]
Over $\Fpb$ one can take any $N\ge |a|^2+|a|$.
\end{maintheorem}

The exponent-sum vector $e(a)$ is the image of $a$ in the abelianization $\Z^B$. If $e(a)=0$, the one-dimensional trivial representation already works: evaluating $D_g$ at the identity gives $e_g(a)=0$. This explains the hypothesis $e(a)\ne0$ in Theorem~\ref{thm:witness}.

\paragraph{Route through the proof.}
Sections~\ref{sec:exceptions} and~\ref{sec:witness-to-nonproj} reduce the classification to Theorem~\ref{thm:witness}. Its proof starts in an infinite module generated by a single Fox-null vector $v$. Section~\ref{sec:fox-module} proves that every vector fixed by a power of $a$ lies on the line $kv$. Section~\ref{sec:completions} retains just the vectors visited as one reads $a$ from left to right and extends the prescribed generator actions to matrices. Finally, Section~\ref{sec:dominance} shows that the characteristic polynomial after removing the forced factor $Z-1$ ranges over a dense open set. Choosing its roots to have $\ell$-power order finishes the construction.

\section{Preliminaries}\label{sec:prelim}

\subsection{Free groups}\label{subsec:free}
Throughout, $F$ is free with a fixed basis $B=\{x_1,\dots,x_d\}$.
\begin{itemize}
\item An element is \emph{primitive} if it belongs to some basis of $F$.
\item It is a \emph{proper power} if it equals $u^k$ with $|k|\ge2$. We regard $1=1^2$ as a proper power.
\item Every $a\ne1$ can be written uniquely as $a=u^k$ with $k\ge1$ and $u$ not a proper power; $u$ is the \emph{maximal root} of $a$.
\item The \emph{exponent-sum vector} of $a$ is $e(a)=(e_g(a))_{g\in B}\in\Z^d$.
\item The exponent sums of a primitive element have greatest common divisor one, since its image in $\Z^d$ belongs to a basis.
\end{itemize}

We use the following standard facts.
\begin{facts}{F}
\item\label{F:malnormal} If $u\ne1$ is not a proper power, then $\langle u\rangle$ is malnormal in $F$: $h\langle u\rangle h^{-1}\cap\langle u\rangle\ne1$ implies $h\in\langle u\rangle$.
\item\label{F:factor-malnormal} A free factor $A$ of $F$ is malnormal. Consequently it is \emph{root-closed}: if $g^m\in A$ with $g^m\ne1$, then $g^m\in A\cap gAg^{-1}$, so $g\in A$.
\item\label{F:factor-of-factor} A free factor of a free factor of $F$ is a free factor of $F$.
\item\label{F:cyclic-factor} If $a$ is not a proper power and lies in a free factor of rank one, then $a$ is primitive.
\item\label{F:hall} (M.~Hall~\cite{Hall}) Free groups are subgroup separable. In particular $\cl{\langle a\rangle}\cong\Zh$ for $a\ne1$, and the induced topology on $\langle a\rangle$ is its full profinite topology.
\end{facts}

\subsection{Fox calculus}\label{subsec:fox}
Let $k$ be a field or $\Z$, and $R=kF$. The (left) Fox derivatives $\partial/\partial g\colon R\to R$ for $g\in B$ are the $k$-linear maps with
\[
\frac{\partial h}{\partial g}=\delta_{hg}\ (h\in B),\qquad \frac{\partial(uw)}{\partial g}=\frac{\partial u}{\partial g}+u\frac{\partial w}{\partial g}\quad(u,w\in F)
\]
\cite{Fox}. If $a=a_1a_2\cdots a_L$ is a reduced word, with $a_i\in B^{\pm1}$, and $P_i=a_1\cdots a_i$ (so $P_0=1$ and $P_L=a$), then
\begin{equation}\label{eq:prefix}
\frac{\partial a}{\partial g}=\sum_{i:\,a_i=g}P_{i-1}\;-\;\sum_{i:\,a_i=g^{-1}}P_i .
\end{equation}
We write $D_g=\partial a/\partial g$ when $a$ is fixed. We use three standard identities.
\begin{facts}{Fox}
\item\label{fox:fund} With augmentation $\varepsilon\colon R\to k$, the fundamental formula is $u-\varepsilon(u)1=\sum_{g\in B}(\partial u/\partial g)(g-1)$ for $u\in R$, in particular $a-1=\sum_g D_g(g-1)$.
\item\label{fox:chain} The chain rule: if $B'$ is another basis, then $\frac{\partial u}{\partial b'}=\sum_{g\in B}\frac{\partial u}{\partial g}\frac{\partial g}{\partial b'}$ for $b'\in B'$.
\item\label{fox:power} $\frac{\partial u^N}{\partial g}=(1+u+\dots+u^{N-1})\frac{\partial u}{\partial g}$.
\end{facts}
If $\rho\colon F\to \mathrm{GL}_n(k)$ is a representation, we extend $\rho$ linearly to $kF$.

\subsection{Profinite groups}\label{subsec:profinite}
For a profinite group $\Gamma$ and a prime $p$, $\cd_p\Gamma\le n$ means that $H^m(\Gamma,M)=0$ for all $m>n$ and all discrete $p$-primary torsion $\Gamma$-modules $M$; it suffices to consider finite $M$. A profinite group $\Gamma$ is \emph{projective} if $\cd\Gamma\le1$, that is, $\cd_p\Gamma\le1$ for every $p$ \cite[\S7.6]{RZ}, \cite[I.\S5.9]{Serre-GC}.
\begin{facts}{P}
\item\label{P:closed} Closed subgroups of projective groups are projective \cite[I.\S3.3]{Serre-GC}.
\item\label{P:torsionfree} Projective profinite groups are torsion-free, since $\cd_q(\Z/q)=\infty$.
\item\label{P:freeprod} A finite free profinite product of projective groups is projective. Indeed, given a continuous map from the product to the target of an epimorphism, lift its restriction on each factor and combine the lifts by the coproduct property. Also $\Z_{P'}$ is a retract of the free profinite group $\Zh$ via the coordinate projection and inclusion, so it is projective. See~\cite[\S\S7.6, 9.1]{RZ}.
\end{facts}
A finitely generated residually finite group $\Gamma$ is \emph{good} (in the sense of Serre) if for every finite $\Gamma$-module $M$ and every $n$, the natural map $H^n(\widehat\Gamma,M)\to H^n(\Gamma,M)$ is an isomorphism \cite[I.2.6, Ex.~2]{Serre-GC}.

\subsection{One-relator groups with torsion}\label{subsec:onerelator}
Let $u\in F$ with $u\ne1$ not a proper power, let $N\ge2$, and put $\Gamma_N=F/\nc{u^N}$, with $C$ the image of $\langle u\rangle$ in $\Gamma_N$.
\begin{facts}{T}
\item\label{T:KMS} (Karrass--Magnus--Solitar \cite{KMS}) $u$ has order exactly $N$ in $\Gamma_N$, and every element of finite order is conjugate into $C$.
\item\label{T:Lyndon} (Lyndon \cite{Lyndon}; see also \cite{Huebschmann}) There is an exact sequence of left $\Z\Gamma_N$-modules
\[
0\to\Z[\Gamma_N/C]\xrightarrow{\ \partial_2\ }(\Z\Gamma_N)^d\xrightarrow{\ \partial_1\ }\Z\Gamma_N\xrightarrow{\ \varepsilon\ }\Z\to0,
\]
with $\partial_1(\lambda e_g)=\lambda(g-1)$ and $\partial_2(hC)=h\sum_{g}\frac{\partial u^N}{\partial g}e_g$.
\end{facts}
The map $\partial_2$ is well defined: by~\ref{fox:power}, $u\frac{\partial u^N}{\partial g}-\frac{\partial u^N}{\partial g}=(u^N-1)\frac{\partial u}{\partial g}$, which vanishes in $\Z\Gamma_N$.
\begin{facts}{T}\setcounter{enumi}{2}
\item\label{T:hyp} (Newman \cite{Newman}) For $N\ge2$, $\Gamma_N$ is hyperbolic.
\item\label{T:Wise} (Wise \cite{Wise}) For $N\ge2$, $\Gamma_N$ is virtually compact special. In particular it is residually finite.
\item\label{T:good} For $N\ge2$, goodness of $\Gamma_N$ follows from its virtual compact specialness in~\ref{T:Wise} and Wilton--Zalesskii~\cite[Proposition~3.2]{WZ}.
\end{facts}

\subsection{The cohomological consequence of projectivity}
\begin{theorem}[{\cite[Proposition~3.5]{JSZ}}]\label{thm:JSZ35}
Let $a\in F$, $a\neq 1$, not a proper power, and $P$ a proper set of primes. If $G(a,P)$ is projective, then $\cd_p\widehat{\Gamma}_k\le1$ for every positive integer $k$ coprime to all primes in $P$ and every $p\in P$, where $\Gamma_k=F/\nc{a^k}$ is the discrete one-relator quotient. Here $\langle a\rangle$ is a maximal cyclic subgroup of $F$, so the single-relator malnormality hypothesis holds.
\end{theorem}

\section{The exceptional cases and rank one}\label{sec:exceptions}

\begin{lemma}\label{lem:same-closure}
Let $a=u^k$ with $u\ne1$ and $k\ge1$, and write $k=k_Pk_{P'}$, where $k_P$ is divisible only by primes in $P$ and $k_{P'}$ only by primes outside $P$. Then $a^P$ and $(u^P)^{k_P}$ generate the same closed subgroup of $\Fh$. In particular $\nc{a^P}=\nc{(u^{k_P})^P}$, and if $k_P=1$ then $G(a,P)=G(u,P)$.
\end{lemma}
\begin{proof}
Identify $\cl{\langle u\rangle}$ with $\Zh=\Z_P\times\Z_{P'}$, sending $u$ to $1$. Then $a\mapsto k$, $a^P\mapsto(k,0)$ and $(u^P)^{k_P}\mapsto(k_P,0)$. Since $k_{P'}$ is a unit in $\Z_P$, the closed subgroups $k\Z_P$ and $k_P\Z_P$ of $\Z_P\times0$ coincide.
\end{proof}

\begin{proposition}\label{prop:exceptions}
Let $P$ be a proper set of primes.
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item If $P=\emptyset$, then $G(a,P)=\Fh$ is projective for every $a$.
\item If $a=1$, then $G(a,P)=\Fh$ is projective.
\item If $a=u^k$ with $u$ primitive and $k$ coprime to every prime in $P$, then $G(a,P)$ is projective.
\end{enumerate}
\end{proposition}
\begin{proof}
In (1) and (2), $a^P=1$, and $\Fh$ is free profinite, hence projective.

For (3), Lemma~\ref{lem:same-closure} with $k_P=1$ gives $G(a,P)=G(u,P)$. Choose a basis with $x_1=u$. Then $\Fh=\cl{\langle x_1\rangle}\amalg\Fh_{d-1}$, where $\Fh_{d-1}$ is generated by $x_2,\ldots,x_d$, and
\[
G(u,P)\cong\big(\cl{\langle x_1\rangle}/\cl{\langle x_1^P\rangle}\big)\amalg\Fh_{d-1}\cong\Z_{P'}\amalg\Fh_{d-1},
\]
which is projective by~\ref{P:freeprod}.
\end{proof}

\begin{proposition}[Rank one]\label{prop:rank1}
Let $d=1$, $a=x^n$, and $P\ne\emptyset$. Then $G(a,P)\cong\Z_{P'}\times\prod_{q\in P}\Z_q/n\Z_q$, which is projective if and only if $n=0$ or $n$ is coprime to every prime in $P$. Hence Theorem~\ref{thm:main} holds for $d=1$.
\end{proposition}
\begin{proof}
Here $\Fh=\Zh$ and $\nc{a^P}=n\Z_P\times 0$. For $n\ne0$ the factor $\Z_q/n\Z_q$ is finite, and trivial exactly when $q\nmid n$; for $n=0$ the quotient is $\Zh$. So the quotient is torsion-free exactly when $n=0$ or $n$ is coprime to $P$, and torsion-free procyclic groups are projective. For $n\ne0$, take the primitive root $x^{\operatorname{sign}(n)}$ and exponent $|n|$.
\end{proof}

\section{How a Fox witness obstructs projectivity}\label{sec:witness-to-nonproj}

\begin{definition}\label{def:witness}
Let $w\in F$, $p$ a prime and $\ell\neq p$ a prime. A \emph{$(p,\ell)$-witness for $w$} is a triple $(q,\rho,v)$ consisting of:
\begin{itemize}
\item a power $q$ of $p$;
\item a representation $\rho\colon F\to \mathrm{GL}_n(\Fq)$;
\item a nonzero row vector $v\in\Fq^n$ with $v\rho(\partial w/\partial g)=0$ for all $g\in B$;
\end{itemize}
such that $\rho(w)^{\ell^j}=I$ for some $j\ge0$.
\end{definition}

The condition $v\rho(\partial w/\partial g)=0$ for all $g$ does not depend on the basis $B$, by the chain rule~\ref{fox:chain}. By~\ref{fox:fund} it implies $v\rho(w)=v$.

\begin{lemma}[Conjugation]\label{lem:conj-witness}
If $(q,\rho,v)$ is a $(p,\ell)$-witness for $w$ and $h\in F$, then $(q,\rho,v\rho(h)^{-1})$ is a $(p,\ell)$-witness for $hwh^{-1}$.
\end{lemma}
\begin{proof}
Write $w'=hwh^{-1}$. The Fox rules give $\partial w'/\partial g=(1-w')\,\partial h/\partial g+h\,\partial w/\partial g$. Put $v'=v\rho(h)^{-1}$. Then $v'\rho(h\,\partial w/\partial g)=v\rho(\partial w/\partial g)=0$. Moreover $v'\rho(w')=v\rho(w)\rho(h)^{-1}=v'$, so $v'\rho(1-w')=0$. Hence $v'$ is Fox-null for $w'$. Finally, $\rho(w')$ is conjugate to $\rho(w)$, so it has the same order.
\end{proof}

\begin{proposition}\label{prop:witness-nonproj}
Let $u\ne1$ not be a proper power, let $P$ be a nonempty proper set of primes, $p\in P$ and $\ell\notin P$. If $u$ has a $(p,\ell)$-witness, then $G(u,P)$ is not projective.
\end{proposition}
\begin{proof}
Let $(q,\rho,v)$ be a $(p,\ell)$-witness with $\rho(u)^{\ell^j}=I$.

Choose $N=\ell^{\max(j,1)}$. The representation factors through $\Gamma=F/\nc{u^N}$, and the image $C=\langle \bar u\rangle$ has order $N$. Regard the column space $M=\Fq^n$ as a finite left $\Fp\Gamma$-module. We shall exhibit a functional on $M^C$ which detects a nonzero class in $H^2(\Gamma,M)$.

The sequence in~\ref{T:Lyndon} remains exact over $\Fp$ because its underlying exact sequences split over $\Z$ (the images are free abelian). Since $p\nmid N$, averaging over $C$ splits $\Fp C\to\Fp$. Thus $\Fp[\Gamma/C]$, induced from the projective $\Fp C$-module $\Fp$, is projective over $\Fp\Gamma$. Applying $\Hom_{\Fp\Gamma}(-,M)$ to this length-two resolution gives
\begin{equation}\label{eq:H2}
 H^2(\Gamma,M)= M^C/\delta(M^d),\qquad
 \delta((m_g)_g)=\sum_g \rho\big(\partial u^N/\partial g\big)m_g .
\end{equation}
The target is $M^C$ because an equivariant map out of $\Fp[\Gamma/C]$ is determined by the image of the coset $C$, which must be $C$-fixed.

Let $E=N^{-1}\sum_{i=0}^{N-1}\rho(u)^i$, the projection onto $M^C$. The Fox-null row $v$ satisfies $v\rho(u)=v$, so $vE=v$. Choose a column $m$ with $vm\ne0$. Then $Em\in M^C$ and $vEm=vm\ne0$. On the other hand, the power rule gives
\[
    v\delta((m_g)_g)=N\sum_g v\rho(\partial u/\partial g)m_g=0 .
\]
Hence $Em$ represents a nonzero class in~\eqref{eq:H2}. By goodness it also gives nonzero continuous cohomology of $\widehat\Gamma$ with coefficients in $M$. This contradicts the bound $\cd_p\widehat\Gamma\le1$ that Theorem~\ref{thm:JSZ35} would give if $G(u,P)$ were projective.
\end{proof}

\begin{proposition}[Powers with a prime of $P$]\label{prop:powers}
Let $a=u^k$ with $u\ne1$ not a proper power and $k\ge2$. If some prime $q\in P$ divides $k$, then $G(a,P)$ has nontrivial torsion. In particular it is not projective.
\end{proposition}
\begin{proof}
\emph{A finite quotient.} By~\ref{T:KMS}, $u$ has order exactly $q$ in $\Gamma_q=F/\nc{u^q}$, and $\Gamma_q$ is residually finite by~\ref{T:Wise}. Hence there is a homomorphism $\pi\colon F\to Q$ onto a finite group with $\pi(u)$ of order $q$. Its continuous extension $\hat\pi\colon\Fh\to Q$ sends $a^P$ to the $P$-part of $\pi(a)=\pi(u)^k=1$. So $\hat\pi$ factors through $G(a,P)$.

\emph{A nontrivial torsion element.} Let $\bar u$ be the image of $u^P$ in $G(a,P)$. Write $k=k_Pk_{P'}$ as in Lemma~\ref{lem:same-closure}. That lemma gives $(u^P)^{k_P}\in\nc{a^P}$, so $\bar u^{\,k_P}=1$. On the other hand, $\hat\pi(u^P)$ is the $P$-part of $\pi(u)$, which equals $\pi(u)\ne1$ since $q\in P$. Thus $\bar u$ is a nontrivial element of finite order, and~\ref{P:torsionfree} applies.
\end{proof}

\subsection*{Deducing the classification}
\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:baby}]
The identity gives the free profinite group in every rank, including rank zero. For $a\ne1$, write $a=u^k$ with $k\ge1$ and $u$ its maximal root. If $G(a,P)$ is projective, Proposition~\ref{prop:powers} shows that no prime in $P$ divides $k$. By Lemma~\ref{lem:same-closure} we can therefore replace $a$ by $u$. Rank one was settled in Proposition~\ref{prop:rank1}.

Suppose that $u$ is nonprimitive. Choose $p\in P$ and $\ell\notin P$. If $e(u)=0$, the trivial representation in characteristic $p$ gives a witness. Otherwise apply Theorem~\ref{thm:witness} to a cyclically reduced conjugate of $u$ and transport the witness by Lemma~\ref{lem:conj-witness}. In both cases Proposition~\ref{prop:witness-nonproj} contradicts projectivity. Hence $u$ is primitive. Proposition~\ref{prop:exceptions} proves the converse. For an indivisible nontrivial word the exponent $k$ is one, giving the corollary.
\end{proof}

\section{The Fox module and its periodic part}\label{sec:fox-module}

Throughout this section $k$ is an arbitrary field, $R=kF$, and $a\in F$ is not primitive and not a proper power. (In particular $a\ne1$.) Right $R$-modules are written with $R$ acting on the right.

\begin{definition}
The \emph{Fox module} of $a$ is the right $R$-module $M_a=R/I_a$, where $I_a=\sum_{g\in B}D_gR$, with distinguished vector $v_a=[1]$.
\end{definition}

By~\ref{fox:fund}, $a-1\in I_a$, so $v_aa=v_a$.

\begin{theorem}\label{thm:periodic}
The vector $v_a$ is nonzero, and $\ker_{M_a}(a^m-1)=kv_a$ for every $m\ge1$.
\end{theorem}

The quotient has a universal property. A row $w$ in any right $R$-module with $wD_g=0$ for every $g$ determines a unique module map $M_a\to wR$ sending $v_a$ to $w$. The theorem says that the relation $v_aa=v_a$ forces just one periodic direction. To prove this we realize $v_a$ as the axis of $a$ in the Cayley tree. A finitely supported cochain on the tree imposes a relation among the axes that cross its support. The two connectivity statements below determine which relations can involve the distinguished axis.

\subsection{Invariance}
\begin{lemma}\label{lem:basis-indep}
The right ideal $I_a$ does not depend on the choice of basis $B$.
\end{lemma}
\begin{proof}
By the chain rule~\ref{fox:chain}, each derivative with respect to a new basis lies in $\sum_gD_gR$, and conversely.
\end{proof}

\begin{lemma}\label{lem:conj-module}
Let $h\in F$ and $a'=hah^{-1}$. Then $I_{a'}=hI_a$. Left multiplication by $h^{-1}$ induces an isomorphism of right $R$-modules $\psi\colon M_{a'}\to M_a$ with $\psi(v_{a'})=v_ah^{-1}$. Consequently Theorem~\ref{thm:periodic} holds for $a$ if and only if it holds for $a'$.
\end{lemma}
\begin{proof}
\emph{The ideals.} We have $\partial a'/\partial g=(1-a')\,\partial h/\partial g+hD_g$, and $1-a'=h(1-a)h^{-1}\in hI_a$, since $1-a\in I_a$ and $I_a$ is a right ideal. Hence $I_{a'}\subseteq hI_a$. Conversely, $hD_g=\partial a'/\partial g-(1-a')\partial h/\partial g$ and $1-a'\in I_{a'}$, so $hI_a\subseteq I_{a'}$.

\emph{The isomorphism.} The map $r\mapsto h^{-1}r$ is an isomorphism of right modules $R\to R$ carrying $hI_a$ onto $I_a$, so it induces $\psi$. Since $\psi$ is a right-module map,
\[
\psi\big(\ker_{M_{a'}}(a'^m-1)\big)=\ker_{M_a}\big(h(a^m-1)h^{-1}\big)=\ker_{M_a}(a^m-1)\,h^{-1}.
\]
The claim follows.
\end{proof}

By Lemma~\ref{lem:conj-module} we may and do assume that $a$ is cyclically reduced, of length $L\ge2$.

\subsection{The line pattern}
Let $T$ be the Cayley tree of $(F,B)$: its vertices are the elements of $F$, its edges are $(h,hg)$ for $h\in F$ and $g\in B$, and $F$ acts by left multiplication. Since $a$ is cyclically reduced, the vertices $a^jP_i$ ($j\in\Z$, $0\le i<L$) span a bi-infinite geodesic $\mathbf{B}$, the \emph{axis} of $a$. It is oriented so that $a$ translates it by $L$ in the positive direction. Let $C=\langle a\rangle$. By~\ref{F:malnormal}, $\Stab(\mathbf{B})=C$. Let $\Lines=\{h\mathbf{B}:h\in F\}$ be the \emph{line pattern} of $a$, consisting of oriented lines.

\begin{lemma}\label{lem:disjoint-ends}
\leavevmode
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item Distinct lines of $\Lines$ have disjoint sets of endpoints in $\partial T$.
\item Each edge of $T$ lies on only finitely many lines of $\Lines$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Suppose $h\mathbf{B}$ and $\mathbf{B}$ share an endpoint $\xi$. The elements $a$ and $hah^{-1}$ translate these lines by the same length $L$. Choose signs $s,t\in\{1,-1\}$ so that $a^s$ and $ha^th^{-1}$ both translate towards $\xi$. They carry a vertex far enough along the common ray to the same vertex, exactly $L$ steps further along it. Freeness of the action gives $ha^th^{-1}=a^s$, and~\ref{F:malnormal} gives $h\in C$, so $h\mathbf{B}=\mathbf{B}$.

(2) An edge $\eta$ lies on $h\mathbf{B}$ if and only if $h^{-1}\eta\subset\mathbf{B}$. The edges of $\mathbf{B}$ form $L$ orbits under $C$, so the set of such $h$ is a finite union of cosets $hC$, giving finitely many lines.
\end{proof}

\begin{definition}
The \emph{decomposition space} $X$ is the quotient of $\partial T$ by the equivalence relation that identifies the two endpoints of each line of $\Lines$. This is an equivalence relation by Lemma~\ref{lem:disjoint-ends}(1). Let $b\in X$ be the image of the endpoints of $\mathbf{B}$, and $\partial\mathbf{B}=\{\xi_-,\xi_+\}$.
\end{definition}

\subsection{Cochains and integration}
Let $C^0_c(T)$ and $C^1_c(T)$ be the $k$-vector spaces of finitely supported functions on vertices and on oriented edges of $T$. They are right $R$-modules via $(\varphi\cdot h)(s)=\varphi(hs)$. Put $D=C^1_c(T)/dC^0_c(T)$, where $(d\psi)(s,t)=\psi(t)-\psi(s)$. Let $k[\Lines]$ be the space of finite formal combinations of lines, with the right action $\mathbf{B}'\cdot h=h^{-1}\mathbf{B}'$.

\begin{lemma}\label{lem:lines-cosets}
The map $h\mathbf{B}\mapsto Ch^{-1}$ is an isomorphism of right $R$-modules $k[\Lines]\cong k[C\backslash F]\cong R/(a-1)R$.
\end{lemma}
\begin{proof}
This is well defined because $\Stab(\mathbf{B})=C$. It is equivariant because $(h\mathbf{B})\cdot g=g^{-1}h\mathbf{B}\mapsto Ch^{-1}g$. The second isomorphism is $k[C\backslash F]=k\otimes_{kC}kF$, whose kernel from $R$ is $(a-1)R$.
\end{proof}

For $\varphi\in C^1_c(T)$ and an oriented line $\mathbf{B}'$, let $\int_{\mathbf{B}'}\varphi$ be the sum of $\varphi$ over the edges of $\mathbf{B}'$, each with sign $\pm1$ according as its orientation agrees with that of $\mathbf{B}'$ or not. By Lemma~\ref{lem:disjoint-ends}(2), $i(\varphi)=\sum_{\mathbf{B}'}\big(\int_{\mathbf{B}'}\varphi\big)\mathbf{B}'$ is a finite sum. Integrals of coboundaries $d\psi$ with $\psi$ finitely supported vanish, so $i$ descends to a map $i\colon D\to k[\Lines]$.

\begin{lemma}\label{lem:coker}
The map $i$ is $R$-linear, and $\coker(i)\cong M_a$, with $[\mathbf{B}]\mapsto v_a$.
\end{lemma}
\begin{proof}
\emph{Linearity.} $i(\varphi\cdot h)(\mathbf{B}')=\int_{h\mathbf{B}'}\varphi$, which is the coefficient of $\mathbf{B}'$ in $i(\varphi)\cdot h$.

\emph{Generators.} $C^1_c(T)$ is generated by the unit cochains $\delta_g$ on the edges $(1,g)$, $g\in B$. Write $a=a_1\cdots a_L$.
\begin{itemize}
\item For a positive occurrence $a_i=g$, the line $P_{i-1}^{-1}\mathbf{B}$ passes through $(1,g)$ in the positive direction. Under Lemma~\ref{lem:lines-cosets} it corresponds to $CP_{i-1}$.
\item For a negative occurrence $a_i=g^{-1}$, the line $P_i^{-1}\mathbf{B}$ passes through $(1,g)$ in the negative direction, and corresponds to $CP_i$.
\item No other lines pass through $(1,g)$.
\end{itemize}
By~\eqref{eq:prefix}, $i(\delta_g)$ is the image of $D_g$ in $R/(a-1)R$.

\emph{Cokernel.} Hence $\coker(i)=R/\big((a-1)R+\sum_gD_gR\big)=M_a$, since $a-1\in I_a$.
\end{proof}

\subsection{Boundary values}
Let $\varphi\in C^1_c(T)$. Since $T$ is a tree, $\varphi=d\psi$ for a function $\psi$ on vertices, unique up to a constant. Outside a finite subtree $K$ containing the support of $\varphi$, $\psi$ is constant on each component of $T\smallsetminus K$. Hence $\psi$ defines a locally constant \emph{boundary function} $\partial\psi\colon\partial T\to k$, and for every line,
\begin{equation}\label{eq:integral-boundary}
\int_{\mathbf{B}'}\varphi=\partial\psi(\xi_+(\mathbf{B}'))-\partial\psi(\xi_-(\mathbf{B}')).
\end{equation}
Recall that $\partial T$ is a Cantor set when $d\ge2$, so it has no isolated points.

\subsection{Connectivity of the decomposition space}
The first assertion is Cashen's connectivity criterion~\cite[Theorem~2.17]{Cashen-lines}. The second follows from his cut-set construction~\cite[Proposition~4.16]{Cashen-lines}.

\begin{theorem}[Cashen]\label{thm:cashen}
Let $a\in F$, $a\neq1$, not a proper power, with line pattern $\Lines$ and decomposition space $X$.
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item If $X$ is not connected, then $F$ splits freely relative to $\langle a\rangle$: there is a nontrivial free splitting of $F$ in which $a$ is elliptic.
\item If $X$ is connected and the image $b$ of the endpoints of a line of $\Lines$ is a cut point of $X$, then $F$ admits a nontrivial splitting as a graph of groups, relative to $\langle a\rangle$, all of whose edge groups are contained in conjugates of $\langle a\rangle$.
\end{enumerate}
\end{theorem}
For the second assertion, apply the published Proposition~4.16 to the single $F$-orbit of the singleton cut set $\{b\}$. Its members are disjoint, pairwise noncrossing cut points. Each is the image of the endpoints of a translate of the axis of the indivisible word $a$. The resulting tree is bipartite, with the stabilizer of each vertex of the first type conjugate to $\langle a\rangle$. Every edge meets a vertex of this type, giving the asserted containment.

\begin{theorem}[Shenitzer, Swarup, Stallings; see {\cite[Theorem~1.1]{Cashen-cyclic}}]\label{thm:SSS}
Let a finitely generated free group split as a graph of groups with one edge and nontrivial cyclic edge group.
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item In an amalgam $A*_{D_0}B_0$, the edge group $D_0$ is a free factor of $A$ or of $B_0$.
\item In an HNN extension $A*_{D_0}$ with stable letter $t$, after interchanging the ends if necessary, conjugating the edge images in $A$, and adjusting $t$, one has $A=\langle z\rangle*B_0$ with $D_0=\langle z\rangle$ and $tzt^{-1}\in B_0$.
\end{enumerate}
\end{theorem}
In the HNN case Cashen places the two images, up to conjugacy, in independent free factors of the base group, with one image equal to its factor. Calling this cyclic factor $\langle z\rangle$ and absorbing the other factors into $B_0$ gives the displayed form. The vertex groups here are finitely generated: express generators of $F$ in normal form and take the subgroup of each vertex group generated by their vertex syllables and the incident edge generators. The normal form theorem forces these subgroups to exhaust the vertex groups.

\begin{proposition}\label{prop:edge-in-factor}
In a nontrivial reduced one-edge splitting of a finitely generated free group $F$ with nontrivial cyclic edge group $D_0$, the group $D_0$ is contained in a conjugate of a proper free factor of $F$.
\end{proposition}
\begin{proof}
\emph{Amalgams.} In an amalgam, by Theorem~\ref{thm:SSS}(1) we may assume $A=D_0*A_0$. Reducedness means $D_0\ne A$, so $A_0\ne1$. Eliminating the amalgamated factor gives $F=A_0*B_0$ with $D_0\le B_0$, and $B_0$ is a proper free factor because $A_0\ne1$.

\emph{HNN extensions.} By Theorem~\ref{thm:SSS}(2), $F=\langle B_0,z,t\mid tzt^{-1}=y\rangle$ with $y\in B_0$. Eliminating $z=t^{-1}yt$ gives $F=B_0*\langle t\rangle$, with $D_0=\langle z\rangle=t^{-1}\langle y\rangle t$ conjugate into the proper free factor $B_0$.
\end{proof}

\begin{proposition}\label{prop:connected}
Suppose $a$ lies in no proper free factor of $F$. Then $X$ and $X\smallsetminus\{b\}$ are connected.
\end{proposition}
\begin{proof}
\emph{$X$ is connected.} Otherwise Theorem~\ref{thm:cashen}(1) gives a nontrivial free splitting with $a$ elliptic. The vertex groups of a nontrivial free splitting are proper free factors, so $a$ lies in a conjugate of a proper free factor, and hence (conjugating) in a proper free factor. This is a contradiction.

\emph{$b$ is not a cut point.} Suppose it is. Theorem~\ref{thm:cashen}(2) gives a nontrivial splitting relative to $\langle a\rangle$, with edge groups contained in conjugates of $\langle a\rangle$. Let $\mathcal{T}$ be its Bass--Serre tree, which we may take minimal. Collapse all edge orbits but one. The resulting tree is still minimal, since the preimage of an invariant subtree is an invariant subtree. So it gives a nontrivial reduced one-edge splitting in which $a$ is elliptic.
\begin{itemize}
\item If the edge group is trivial, this is a free splitting with $a$ elliptic, which is impossible as above.
\item Otherwise the edge group is $D_0=h\langle a^m\rangle h^{-1}$ for some $m\ne0$ and $h\in F$. By Proposition~\ref{prop:edge-in-factor}, $D_0$ lies in a conjugate of a proper free factor. Hence $a^m$ lies in a proper free factor $A$, and by~\ref{F:factor-malnormal} so does $a$. This is a contradiction.
\end{itemize}
\end{proof}

\subsection{Periodic vectors in the minimal free factor}\label{subsec:proof-periodic-1}

\begin{lemma}\label{lem:inj}
Assume $X$ and $X\smallsetminus\{b\}$ are connected. Then $i\colon D\to k[\Lines]$ is injective, and $\mathbf{B}\notin i(D)$. In particular $v_a\neq0$.
\end{lemma}
\begin{proof}
\emph{Injectivity.} Let $\varphi=d\psi$ with $i(\varphi)=0$. By~\eqref{eq:integral-boundary}, $\partial\psi$ takes equal values at the two endpoints of every line. So it descends to a locally constant function on $X$, which is constant, say equal to $c$, because $X$ is connected. Then $\psi-c$ vanishes on every component of $T\smallsetminus K$, so it is finitely supported. Hence $[\varphi]=0$ in $D$.

\emph{The line $\mathbf{B}$ is not in the image.} Suppose $i(\varphi)=\mathbf{B}$. Then $\partial\psi$ takes equal values at the endpoints of every line other than $\mathbf{B}$. The set $\partial T\smallsetminus\partial\mathbf{B}$ is the full preimage of $X\smallsetminus\{b\}$, and it is open. So the restriction of the quotient map to it is a quotient map, and $\partial\psi|_{\partial T\smallsetminus\partial\mathbf{B}}$ descends to a locally constant function on the connected space $X\smallsetminus\{b\}$, hence is constant. Since $\partial T$ has no isolated points and $\partial\psi$ is locally constant, $\partial\psi$ is constant on all of $\partial T$. Then $\int_{\mathbf{B}}\varphi=0$ by~\eqref{eq:integral-boundary}, a contradiction.

\emph{Conclusion.} By Lemma~\ref{lem:coker}, $v_a$ is the image of $\mathbf{B}$, so $v_a\ne0$.
\end{proof}

\begin{lemma}\label{lem:coinv}
Assume $X\smallsetminus\{b\}$ is connected, let $m\ge1$ and $H=\langle a^m\rangle$. The map induced by $i$ on $H$-coinvariants, $i_H\colon D_H\to k[\Lines]_H$, is injective.
\end{lemma}
\begin{proof}
\emph{Identifying the coinvariants.} $H$ acts freely on vertices and edges of $T$. So taking coinvariants identifies $C^j_c(T)_H$ with $C^j_c(Y)$ for the quotient graph $Y=H\backslash T$, via $\varphi\mapsto(\bar s\mapsto\sum_{h\in H}\varphi(hs))$. By right exactness, $D_H=C^1_c(Y)/dC^0_c(Y)$. Also $k[\Lines]_H=k[H\backslash\Lines]$. The graph $Y$ consists of the circle $H\backslash\mathbf{B}$ with trees attached.

\emph{Computing $i_H$.} For $c\in C^1_c(Y)$ choose a finitely supported cochain $\varphi$ on $T$ whose orbit sum is $c$.
\begin{itemize}
\item The orbit $\{\mathbf{B}\}$ is a singleton, and the coefficient of $i_H(c)$ at $\mathbf{B}$ is $\int_{\mathbf{B}}\varphi$, which is the period of $c$ around the core circle.
\item On every other orbit $H$ acts freely, by Lemma~\ref{lem:disjoint-ends}(1) and~\ref{F:malnormal}. The coefficient there is $\sum_{h\in H}\int_{h\mathbf{B}'}\varphi$, which is the signed sum of $c$ along the projection of $\mathbf{B}'$ to $Y$.
\end{itemize}

\emph{The kernel.} Suppose $i_H(c)=0$.
\begin{itemize}
\item The period of $c$ on the core circle vanishes, and $H^1(Y;k)$ is detected by that period, so $c=df$ for a function $f$ on vertices of $Y$.
\item Let $\tilde f$ and $\tilde c=d\tilde f$ be the $H$-invariant lifts to $T$. Since $c$ has finite support, $\tilde c$ vanishes outside a neighbourhood $N_R(\mathbf{B})$ of $\mathbf{B}$ of bounded radius. So $\tilde f$ is constant on each component of $T\smallsetminus N_R(\mathbf{B})$, and defines a locally constant function $\partial\tilde f$ on $\partial T\smallsetminus\partial\mathbf{B}$.
\item Each line $\mathbf{B}'\ne\mathbf{B}$ meets $N_R(\mathbf{B})$ in a bounded set, by Lemma~\ref{lem:disjoint-ends}(1). So the vanishing coefficient at its orbit says $\partial\tilde f(\xi_+(\mathbf{B}'))=\partial\tilde f(\xi_-(\mathbf{B}'))$.
\item As in Lemma~\ref{lem:inj}, $\partial\tilde f$ descends to $X\smallsetminus\{b\}$ and is therefore constant, say $c_0$.
\item Choose a finite connected subgraph $K\subset Y$ containing the core circle and the support of $c$. Each component of $Y\smallsetminus K$ is a tree on which $f$ is constant, equal to its boundary value $c_0$.
\end{itemize}
Hence $f-c_0$ is finitely supported, and $c=d(f-c_0)$ is zero in $D_H$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periodic} when $a$ lies in no proper free factor]
By Proposition~\ref{prop:connected} and Lemma~\ref{lem:inj}, $v_a\ne0$. Let $m\ge1$ and $H=\langle a^m\rangle$, and let $s\in k[\Lines]$ represent a vector of $M_a$ fixed by $a^m$.

\emph{Reducing to the coinvariants.} Since the vector is fixed, $s(a^m-1)=i(d')$ for some $d'\in D$. The image of $s(a^m-1)$ in $k[\Lines]_H$ is $0$. By Lemma~\ref{lem:coinv}, $[d']=0$ in $D_H$, so $d'\in D\cdot(a^m-1)$, using that $H$ is cyclic and abelian. Write $d'=d(a^m-1)$.

\emph{Finite orbits.} Then $(s-i(d))(a^m-1)=0$ in $k[\Lines]$. So the finite support of $s-i(d)$ is a union of finite $H$-orbits of lines. A line $h\mathbf{B}$ with finite $H$-orbit satisfies $h^{-1}a^{mj}h\in\Stab(\mathbf{B})=C$ for some $j\ge1$, so $h\in C$ by~\ref{F:malnormal}. Thus $s-i(d)\in k\mathbf{B}$, and the class of $s$ lies in $kv_a$.
\end{proof}

\subsection{Passing to the ambient free group}
Let $H_0$ be a free factor of $F$ of least rank containing $a$.
\begin{itemize}
\item By~\ref{F:factor-of-factor}, $a$ lies in no proper free factor of $H_0$.
\item By~\ref{F:cyclic-factor} and non-primitivity, $\operatorname{rank}H_0\ge2$.
\item The element $a$ is not primitive in $H_0$, since a basis of $H_0$ extends to a basis of $F$.
\end{itemize}
By Lemmas~\ref{lem:basis-indep} and~\ref{lem:conj-module} we may compute with a basis $B_0$ of $H_0$, extended to a basis $B=B_0\sqcup B_1$ of $F$, in which $a$ is cyclically reduced. Then $\partial a/\partial g=0$ for $g\in B_1$, and for $g\in B_0$ the derivative $\partial a/\partial g$ lies in $kH_0$ and coincides with the one computed in $H_0$. Hence
\[
I_a=I^{H_0}_a\cdot kF,\qquad M_a=M^{H_0}_a\otimes_{kH_0}kF=\bigoplus_{H_0f\in H_0\backslash F}M^{H_0}_a\otimes f,
\]
since $kF$ is a free left $kH_0$-module on any set of right coset representatives. In particular $v_a=v^{H_0}_a\otimes1\ne0$ by the case already proved.

Right multiplication by $a^m$ permutes the summands, sending the summand of $H_0f$ to that of $H_0fa^m$. A vector fixed by $a^m$ has finite support, which is therefore a union of finite orbits of cosets. If $H_0fa^{mj}=H_0f$ with $j\ge1$, then $fa^{mj}f^{-1}\in H_0$; also $a^{mj}\in H_0$, so $f\in H_0$ by~\ref{F:factor-malnormal}. Thus fixed vectors lie in the summand $M^{H_0}_a\otimes1$, on which $a^m$ acts as on $M^{H_0}_a$. By the case already proved, they form $kv_a$. This completes the proof of Theorem~\ref{thm:periodic}. \qed

\begin{remark}
Theorem~\ref{thm:periodic} implies a mod-$p$ analogue of Umirbaev's primitivity criterion: for any field $k$, the Fox row of a non-primitive $a$ that is not a proper power is not right-unimodular over $kF$, since otherwise $M_a=0$.
\end{remark}

\section{Completions of the prefix action}\label{sec:completions}

The Fox relations inspect only the finitely many prefixes of $a$. Their span remembers the part of each generator's action needed to evaluate those relations. We embed this span into a larger space, prescribe each generator there only where a step of the word requires it, and vary its remaining matrix entries. From now on $k=\Fpb$. The element $a$ is cyclically reduced of length $L\ge2$, not primitive, not a proper power, with nonzero exponent-sum vector. We write $M=M_a$, $v=v_a$, $a=a_1\cdots a_L$, and $P_i=a_1\cdots a_i$, The prefix vectors $vP_i$ are indexed cyclically since $vP_L=vP_0$.

\subsection{The partial action}
Let $U=\operatorname{span}_k\{vP_i:0\le i<L\}\subseteq M$ and $r=\dim U\le L$. For $g\in B$, an \emph{occurrence} of $g$ is an index $i$ with $a_i=g^{\pm1}$; let $c_g$ be the number of occurrences, so $\sum_gc_g=L$. To each occurrence $o=i$ attach the pair
\[
(\mathrm{t}_o,\mathrm{h}_o)=\begin{cases}(vP_{i-1},vP_i)&\text{if }a_i=g,\\ (vP_i,vP_{i-1})&\text{if }a_i=g^{-1},\end{cases}
\]
so that $\mathrm{t}_og=\mathrm{h}_o$ in $M$. Let $S_g=\operatorname{span}\{\mathrm{t}_o\}\subseteq U$, $s_g=\dim S_g$, and let $\phi_g\colon S_g\to U$ be the restriction of right multiplication by $g$ on $M$. Since $g$ acts invertibly on $M$, $\phi_g$ is a well-defined injective linear map, with $\phi_g(\mathrm{t}_o)=\mathrm{h}_o$.

For $n\ge r$ fix an embedding $\iota\colon U\hookrightarrow V=k^n$ onto the span of the first $r$ coordinates; vectors of $V$ are rows, and matrices act on the right.

\begin{definition}
The \emph{completion variety} $\mathcal{C}_n$ is the set of tuples $(X_g)_{g\in B}$ of invertible $n\times n$ matrices with $\iota(s)X_g=\iota(\phi_g(s))$ for all $s\in S_g$. Each tuple defines $\rho\colon F\to \mathrm{GL}_n(k)$ with $\rho(g)=X_g$; write $A=\rho(a)$.
\end{definition}

The conditions on $X_g$ prescribe its action on the $s_g$-dimensional subspace $\iota(S_g)$. Hence $\mathcal{C}_n$ is a nonempty principal open subset, namely the complement of $\prod_g\det X_g=0$, of an affine space of dimension
\[
D_n=\sum_{g\in B}n(n-s_g).
\]
Indeed, each $\phi_g$ is injective, so the prescription extends to an invertible matrix. In particular $\mathcal{C}_n$ is irreducible, and its coordinate ring is a localization of a polynomial ring, hence a UFD.

\begin{lemma}\label{lem:foxnull}
For every point of $\mathcal{C}_n$:
\begin{itemize}
\item $\iota(v)\rho(P_i)=\iota(vP_i)$ for $0\le i\le L$;
\item $\iota(v)\rho(D_g)=0$ for every $g\in B$;
\item $\iota(v)A=\iota(v)$.
\end{itemize}
In particular, $\det(ZI-A)$ is divisible by $Z-1$.
\end{lemma}
\begin{proof}
\emph{Prefixes.} Induction on $i$. If $a_i=g$, then $\iota(vP_{i-1})X_g=\iota(\phi_g(vP_{i-1}))=\iota(vP_i)$. If $a_i=g^{-1}$, then $\iota(vP_i)X_g=\iota(vP_{i-1})$, so $\iota(vP_{i-1})X_g^{-1}=\iota(vP_i)$.

\emph{Fox derivatives.} By~\eqref{eq:prefix}, $\iota(v)\rho(D_g)=\iota(vD_g)$, and $vD_g=[D_g]=0$ in $M$.

\emph{Fixed vector.} The case $i=L$ gives $\iota(v)A=\iota(va)=\iota(v)$.
\end{proof}

We identify $U$ with $\iota(U)$ and write $f_n(Z)=\det(ZI-A)/(Z-1)\in k[\mathcal{C}_n][Z]$, a monic polynomial of degree $n-1$.

\subsection{Following a possible eigenvector}
To make the forced eigenvalue $1$ simple, we must exclude both a second independent fixed vector and a generalized eigenvector mapping to $v$ under $A-I$. To understand the other eigenvalues, we follow an eigenvector with unspecified eigenvalue $z\ne1$. This gives three incidence varieties
\begin{align*}
\mathcal{I}^{\mathrm{mov}}&=\{(X,u_0,z):\ X\in\mathcal{C}_n,\ z\in k^\times\smallsetminus\{1\},\ 0\ne u_0\in V,\ u_0A=zu_0\},\\
\mathcal{I}^{1}&=\{(X,u_0):\ X\in\mathcal{C}_n,\ u_0\notin kv,\ u_0A=u_0\},\\
\mathcal{I}^{\mathrm{inh}}&=\{(X,u_0):\ X\in\mathcal{C}_n,\ u_0A=u_0+v\}.
\end{align*}
For a point of any of them put $u_i=u_0\rho(P_i)$ for $0\le i\le L$. Thus
\[
u_L=zu_0\ \text{ for }\mathcal{I}^{\mathrm{mov}},\qquad u_L=u_0\ \text{ for }\mathcal{I}^1,\qquad u_L=u_0+v\ \text{ for }\mathcal{I}^{\mathrm{inh}}.
\]
For each occurrence $o=i$ of $g$ define the \emph{actual tail and head}
\[
(t_o,h_o)=(u_{i-1},u_i)\ \text{ if }a_i=g,\qquad (t_o,h_o)=(u_i,u_{i-1})\ \text{ if }a_i=g^{-1},
\]
so that $t_oX_g=h_o$. Let $E=k^L$ with basis $e_0,\dots,e_{L-1}$ indexed by $\Z/L$, and $\tau\colon E\to V$, $e_i\mapsto u_i$. The \emph{tail index} $\operatorname{t}(o)\in\Z/L$ and \emph{head index} $\operatorname{h}(o)$ are the indices of the corresponding prefixes. Then there are nonzero scalars $\alpha_o,\beta_o\in\{1,z,z^{-1}\}$ with
\[
t_o\equiv\alpha_o\,\tau(e_{\operatorname{t}(o)}),\qquad h_o\equiv\beta_o\,\tau(e_{\operatorname{h}(o)})\pmod U,
\]
the scalars differing from $1$ only at the wrap-around occurrence. For $\mathcal{I}^{\mathrm{inh}}$ the congruences use $v\in U$.

Put $J=\tau^{-1}(U)=\ker(E\to V/U)$ and $q=\dim J$. For each $g$ let $k^{c_g}$ have basis $(\epsilon_o)$ indexed by the occurrences of $g$, define the tail and head maps
\[
\mathrm T_g,\ \mathrm H_g\colon k^{c_g}\to E,\qquad \mathrm T_g\epsilon_o=\alpha_oe_{\operatorname{t}(o)},\quad \mathrm H_g\epsilon_o=\beta_oe_{\operatorname{h}(o)},
\]
and put
\[
J_g=\Big\{\gamma\in k^{c_g}:\ \sum_o\gamma_ot_o\in S_g\Big\},\qquad j_g=\dim J_g.
\]
If $\gamma\in J_g$ then $\sum\gamma_oh_o=\big(\sum\gamma_ot_o\big)X_g=\phi_g\big(\sum\gamma_ot_o\big)\in U$. Hence
\begin{equation}\label{eq:TJ}
\mathrm T_g(J_g)\subseteq J,\qquad \mathrm H_g(J_g)\subseteq J .
\end{equation}

\begin{lemma}\label{lem:cosets}
\leavevmode
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item The right cosets $CP_0,\dots,CP_{L-1}$ are distinct.
\item For each occurrence $o$ of $g$, $CP_{\operatorname{t}(o)}\,g=CP_{\operatorname{h}(o)}$.
\item The tail indices of the occurrences of a fixed $g$ are distinct, and so are their head indices.
\item The occurrences, viewed as edges joining $\operatorname{t}(o)$ and $\operatorname{h}(o)$, form a cycle graph $\Theta_L$ on the vertex set $\Z/L$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The $P_i$, $0\le i<L$, are the vertices of a fundamental domain for the translation of $\mathbf{B}$ by $a$. So their $C$-orbits are distinct.

(2) This is $P_{i-1}g=P_i$, respectively $P_ig=P_{i-1}$, together with $CP_L=Ca=C=CP_0$.

(3) An outgoing $g$-edge of the quotient graph $C\backslash T$ is determined by its initial vertex. The core circle of $C\backslash T$, which is the image of $\mathbf{B}$, is an embedded circle of length $L$ because $a$ is cyclically reduced. So two occurrences of $g$ with the same tail coset would be the same edge of this circle. Heads are handled the same way.

(4) Occurrence $i$ joins $i-1$ and $i$.
\end{proof}

\begin{proposition}[The cyclic inequality]\label{prop:cyclic-ineq}
For every point of the three incidence varieties,
\[
\sum_{g\in B}j_g\le q .
\]
If equality holds, then either $q=0$, or $q=L$ and $J_g=k^{c_g}$ for every $g$.
\end{proposition}
\begin{proof}
\emph{An invariant order.} The maximal cyclic subgroup $C$ is left relatively convex in $F$~\cite[Corollary~1.8]{ADS}. Thus there is a total order on $F/C$ invariant under left multiplication. Composing with inversion $fC\mapsto Cf^{-1}$ gives a total order $\preceq$ on $C\backslash F$ invariant under right multiplication. Order the coordinates of $E$ by $i\preceq j$ if and only if $CP_i\preceq CP_j$; this is a total order by Lemma~\ref{lem:cosets}(1).

\emph{Leading indices.} For a subspace $W\subseteq E$ let $\lead(W)$ be the set of maximal indices of supports of nonzero vectors of $W$. Then $|\lead(W)|=\dim W$, and $\lead(W)\subseteq\lead(W')$ whenever $W\subseteq W'$.

Order the occurrences of $g$ by their tail indices. By Lemma~\ref{lem:cosets}(2) and right invariance of $\preceq$, the head indices then appear in the same order. Since $\mathrm T_g$ and $\mathrm H_g$ send distinct basis vectors to nonzero multiples of distinct basis vectors (Lemma~\ref{lem:cosets}(3)), we get $\lead(\mathrm T_gW)=\operatorname{t}(\lead W)$ and $\lead(\mathrm H_gW)=\operatorname{h}(\lead W)$ for $W\subseteq k^{c_g}$.

\emph{Counting.} Call an occurrence $o$ of $g$ \emph{marked} if $o\in\lead(J_g)$; there are $j_g$ of them. By~\eqref{eq:TJ}, both $\operatorname{t}(o)$ and $\operatorname{h}(o)$ lie in $\Lambda=\lead(J)$, a set of $q$ vertices of $\Theta_L$. The marked occurrences, over all $g$, are distinct edges of $\Theta_L$ with both endpoints in $\Lambda$.
\begin{itemize}
\item If $\Lambda\ne\Z/L$, the subgraph of the cycle $\Theta_L$ induced on $\Lambda$ is a disjoint union of paths, so it has at most $\max(q-1,0)$ edges.
\item If $\Lambda=\Z/L$, there are at most $L=q$ edges.
\end{itemize}
This proves the inequality, with equality only if $q=0$ or $q=L$.

\emph{The equality case.} If $q=L$ and equality holds, then $\sum_gj_g=L=\sum_gc_g$, so $J_g=k^{c_g}$ for all $g$.
\end{proof}

\subsection{Dimension estimates}
There are two competing effects in a trajectory. Each independent relation among the prefix rows modulo $U$ removes an $n$-dimensional choice of a vector. Each redundant generator prescription can restore $n$ matrix parameters. The cyclic inequality says the second effect can cancel the first only at the two extremes. Away from them, the loss of at least $n$ parameters eventually exceeds the cost of choosing the relation space.
Call a point \emph{main} if $q=0$, \emph{internal} if $q=L$ and $J_g=k^{c_g}$ for all $g$, and \emph{strict} if $\sum_gj_g<q$. By Proposition~\ref{prop:cyclic-ineq} every point is of exactly one of these types. Each type is a constructible subset.

\begin{lemma}\label{lem:dim-strict}
Let $\epsilon=1$ for $\mathcal{I}^{\mathrm{mov}}$ and $\epsilon=0$ for $\mathcal{I}^1$ and $\mathcal{I}^{\mathrm{inh}}$. The strict locus has dimension at most $D_n-n+L^2+\epsilon$. In particular, for $n\ge L^2+2$ it has dimension at most $D_n-1-(1-\epsilon)$.
\end{lemma}
\begin{proof}
\emph{The trajectory data.} Map a point to its tuple $(u_0,\dots,u_{L-1})$, together with $z$ in the moving case. The tuples with given $J$, $\dim J=q$, are determined by a subspace $J$ in the Grassmannian ($q(L-q)$ parameters), a map $J\to U$ ($qr$ parameters), and the images of a basis of a complement ($n(L-q)$ parameters). So their dimension is at most $q(L-q)+qr+n(L-q)+\epsilon$.

\emph{The fibre.} Over a fixed tuple, $X_g$ is subject to $t_oX_g=h_o$ for all occurrences $o$ of $g$, in addition to the prescription on $S_g$. The span of $S_g$ and the $t_o$ has dimension $s_g+c_g-j_g$. So the fibre is contained in an affine space of dimension $\sum_gn(n-s_g-c_g+j_g)=D_n-n\sum_g(c_g-j_g)$.

\emph{Adding up.} In the strict locus $\sum_g(c_g-j_g)\ge L-q+1$. So the dimension is at most
\[
D_n-n(L-q+1)+q(L-q)+qr+n(L-q)+\epsilon=D_n-n+q(L-q+r)+\epsilon,
\]
and $q(L-q+r)\le q(2L-q)\le L^2$.
\end{proof}

\begin{lemma}\label{lem:internal}
The internal locus of $\mathcal{I}^{\mathrm{mov}}$, $\mathcal{I}^1$ and $\mathcal{I}^{\mathrm{inh}}$ is empty.
\end{lemma}
\begin{proof}
At an internal point all $u_i\in U$, and every actual tail $t_o$ lies in $S_g$. This includes the actual last tail when the last letter is inverse, because the definition of $J_g$ uses that tail before reduction modulo $U$.

Hence each step of the trajectory is right multiplication by $a_i$ in $M$, and $u_0\cdot a=u_L$ in $M$.
\begin{itemize}
\item \emph{$\mathcal{I}^{\mathrm{mov}}$.} We get $u_0a=zu_0$ with $z\ne1$. Since $z\in\Fpb^\times$ has finite order $m$, $u_0a^m=u_0$. Theorem~\ref{thm:periodic} gives $u_0\in kv$, whence $z=1$, a contradiction.
\item \emph{$\mathcal{I}^1$.} We get $u_0a=u_0$, so $u_0\in kv$ by Theorem~\ref{thm:periodic}, which is excluded.
\item \emph{$\mathcal{I}^{\mathrm{inh}}$.} We get $u_0a=u_0+v$. Since $va=v$, this gives $u_0a^p=u_0+pv=u_0$, so $u_0\in kv$ and $u_0a=u_0$. Then $v=0$, contradicting Theorem~\ref{thm:periodic}.
\end{itemize}
\end{proof}

\begin{lemma}\label{lem:main-locus}
Let $n\ge r+L$.
\begin{enumerate}\renewcommand{\labelenumi}{(\arabic{enumi})}
\item The main locus of $\mathcal{I}^{\mathrm{mov}}$ is irreducible of dimension $D_n+1$.
\item The main loci of $\mathcal{I}^1$ and $\mathcal{I}^{\mathrm{inh}}$ have dimension at most $D_n$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The free prefix rows.} At a main point the $u_0,\dots,u_{L-1}$ are linearly independent modulo $U$, so all $j_g=0$. For $\mathcal{I}^{\mathrm{mov}}$ the base
\[
\mathcal{B}_0=\{(u_0,\dots,u_{L-1},z):\ u_i\text{ independent modulo }U,\ z\in k^\times\smallsetminus\{1\}\}
\]
is an irreducible open subset of $V^L\times\Gm$. It is nonempty since $n\ge r+L$.

\emph{The fibres.} Over a point of $\mathcal{B}_0$, each $X_g$ is prescribed on $\iota(S_g)\oplus\operatorname{span}\{t_o\}$, a subspace of dimension $s_g+c_g$. The prescribed images $\phi_g(S_g)\subseteq U$ together with the heads $h_o$ are also linearly independent: the heads are nonzero multiples of distinct $u_i$ modulo $U$. Hence the compatible $(X_g)$ form a nonempty open subset of an affine space of dimension $\sum_gn(n-s_g-c_g)=D_n-nL$. Before imposing invertibility, the solutions form a locally trivial affine bundle: a nonzero maximal minor of each domain matrix supplies local coordinates for its free entries.

\emph{Conclusion.} The main locus is an open subset of this bundle; the trajectory is determined by $(X,u_0,z)$. So it is irreducible of dimension $nL+1+D_n-nL=D_n+1$. The same count without $z$ gives (2).
\end{proof}

\subsection{The generic moving polynomial}

\begin{theorem}\label{thm:irred}
Let $n\ge L^2+2$. Then $f_n(1)\ne0$ in $k(\mathcal{C}_n)$, and $f_n$ is irreducible and separable over $k(\mathcal{C}_n)$.
\end{theorem}
\begin{proof}
Note that $n\ge L^2+2\ge r+L$.

\emph{The moving hypersurface is irreducible.} Let
\[
\mathcal{H}=\{(X,z)\in\mathcal{C}_n\times(k^\times\smallsetminus\{1\}):\ \det(zI-A)=0\}.
\]
It is the zero set of one regular function on an irreducible variety of dimension $D_n+1$, and it is proper: for fixed $X$ only the finitely many eigenvalues $z$ of $A$ give points of $\mathcal{H}$. It is nonempty: take any point $X'$ of $\mathcal{C}_{n-1}$ and adjoin a one-dimensional character $\chi$ of $F$ with $\chi(a)=c\ne1$. Such $\chi$ exists because $e(a)\ne0$ and $k$ is algebraically closed: if $e_g(a)\ne0$, put $\chi(g)=t$ with $t^{e_g(a)}=c$ and $\chi=1$ on the other generators. The point $X'\oplus\chi$ lies in $\mathcal{C}_n$, since $U$ sits in the first $r\le n-1$ coordinates, and $(X'\oplus\chi,c)\in\mathcal{H}$.

So every irreducible component of $\mathcal{H}$ has dimension $D_n$. The projection $\mathcal{I}^{\mathrm{mov}}\to\mathcal{H}$ is surjective. By Lemmas~\ref{lem:dim-strict} and~\ref{lem:internal}, the image of the non-main part has dimension $<D_n$. Hence every component of $\mathcal{H}$ is contained in the closure of the image of the main locus, which is irreducible by Lemma~\ref{lem:main-locus}. Thus $\mathcal{H}$ is irreducible.

\emph{The forced root is generically simple.}
\begin{itemize}
\item The main locus of $\mathcal{I}^1$ is stable under $u_0\mapsto cu_0$, $c\in k^\times$. So its image in $\mathcal{C}_n$ has dimension at most $D_n-1$ by Lemma~\ref{lem:main-locus}(2). Its strict and internal loci have image of dimension $<D_n$ (Lemmas~\ref{lem:dim-strict}, \ref{lem:internal}).
\item The main locus of $\mathcal{I}^{\mathrm{inh}}$ is stable under $u_0\mapsto u_0+cv$. This preserves the defining equation because $vA=v$. It also preserves the type of point, since it changes each $u_i$ by $c\,vP_i\in U$ and each tail by an element of $S_g$. So the same bound holds.
\end{itemize}
Hence a generic $X\in\mathcal{C}_n$ satisfies $\ker(A-I)=kv$ on rows, and $v\notin V(A-I)$. Therefore $1$ is an eigenvalue of algebraic multiplicity one, and $f_n(1)\ne0$.

\emph{There is one irreducible factor.} Since $k[\mathcal{C}_n]$ is a UFD and $f_n$ is monic, Gauss's lemma gives a factorization $f_n=\prod g_i^{m_i}$ into distinct monic irreducibles of $k[\mathcal{C}_n][Z]$, which remain irreducible over $k(\mathcal{C}_n)$.
\begin{itemize}
\item Each $g_i$ has constant term a unit, dividing $\pm\det A$. Moreover $g_i(1)\neq0$ since $f_n(1)\ne0$.
\item So $V(g_i)\cap\{z\ne1\}$ is a nonempty component of $\mathcal{H}$, and distinct $g_i$ give distinct components.
\end{itemize}
Irreducibility of the moving hypersurface gives a single factor: $f_n=g^m$.

\emph{A simple specialization detects separability.} Let $X_0=X'\oplus\chi$ with $c=\chi(a)\notin\{1\}\cup\operatorname{spec}(\rho_{X'}(a))$. Then $c$ is a simple root of $\det(ZI-A_{X_0})$, hence of $f_n(X_0,Z)$, and $(X_0,c)\in\mathcal{H}=V(g)$.
\begin{itemize}
\item If $m\ge2$, the root $c$ of $g(X_0,Z)$ would have multiplicity at least $2$ in $f_n(X_0,Z)$.
\item If $g$ were inseparable over $k(\mathcal{C}_n)$, then $g\in k[\mathcal{C}_n][Z^p]$, and every root of every specialization of $g$ would be multiple.
\end{itemize}
Both contradict simplicity of $c$.
\end{proof}

\section{Dominance and the construction of witnesses}\label{sec:dominance}

Why should the eigenvalues vary independently? Adding a one-dimensional character adds one freely chosen root. If the dimension of the polynomial image grows by only one, its generic polynomial comes from precisely this construction. The new root is independent of the old ones. Irreducibility then makes every root play the same role.

Let $\mathrm{Pol}_m$ be the variety of monic polynomials of degree $m$ in $Z$ with nonzero constant term. For $m\ge1$ it is isomorphic to $\mathbb{A}^{m-1}\times\Gm$, of dimension $m$. Set $\mathrm{Pol}_0=\{1\}$. Let
\[
\Phi_n\colon\mathcal{C}_n\to\mathrm{Pol}_{n-1},\quad X\mapsto f_n(X,Z),
\]
let $\mathcal{Z}_n$ be the closure of its image, which is irreducible, and put $d_n=\dim\mathcal{Z}_n$ and $h_n=(n-1)-d_n\ge0$.

\begin{lemma}\label{lem:monotone}
For $n\ge r$ we have $h_{n+1}\le h_n$, and $h_r\le r-1$.
\end{lemma}
\begin{proof}
\emph{The bound at $n=r$.} $\mathcal{C}_r\ne\emptyset$ gives $d_r\ge0$.

\emph{Monotonicity.} The multiplication map $\mu\colon\mathrm{Pol}_{n-1}\times\Gm\to\mathrm{Pol}_n$, $(Q,c)\mapsto(Z-c)Q$, is finite, being a restriction of the root cover. Adjoining characters as in the proof of Theorem~\ref{thm:irred} shows $\mu(\Phi_n(\mathcal{C}_n)\times\Gm)\subseteq\Phi_{n+1}(\mathcal{C}_{n+1})$. Hence $\mu(\mathcal{Z}_n\times\Gm)\subseteq\mathcal{Z}_{n+1}$ is closed and irreducible of dimension $d_n+1$, so $d_{n+1}\ge d_n+1$.
\end{proof}

\begin{proposition}\label{prop:defect-drop}
Let $n\ge L^2+1$. If $h_{n+1}=h_n$, then $h_{n+1}=0$.
\end{proposition}
\begin{proof}
\emph{The generic polynomial factors.} If $h_{n+1}=h_n$, then $\mu(\mathcal{Z}_n\times\Gm)$ is a closed irreducible subset of $\mathcal{Z}_{n+1}$ of the same dimension, so it equals $\mathcal{Z}_{n+1}$. Let $K=k(\mathcal{Z}_{n+1})$, which is generated by the coefficients of the generic polynomial $\Phi_{\mathrm{gen}}\in K[Z]$. The finite dominant map $\mathcal{Z}_n\times\Gm\to\mathcal{Z}_{n+1}$ embeds $K$ into $k(\mathcal{Z}_n)(c)$, with $c$ transcendental over $k(\mathcal{Z}_n)$, and over this field $\Phi_{\mathrm{gen}}=(Z-c)Q_{\mathrm{gen}}$. So one root of $\Phi_{\mathrm{gen}}$, namely $c$, is transcendental over the field generated over $k$ by the other roots, which are the roots of $Q_{\mathrm{gen}}$ and are algebraic over $k(\mathcal{Z}_n)$.

\emph{Transitivity.} On the other hand $K\subseteq k(\mathcal{C}_{n+1})$ and $\Phi_{\mathrm{gen}}=f_{n+1}$. By Theorem~\ref{thm:irred}, applicable since $n+1\ge L^2+2$, it is irreducible and separable over $k(\mathcal{C}_{n+1})$, hence over $K$. So the Galois group of its splitting field over $K$ acts transitively on its roots. Since Galois automorphisms fix $k$ and permute roots, every root is transcendental over the field generated over $k$ by the remaining roots.

\emph{Conclusion.} Then the $n$ roots are algebraically independent over $k$: a minimal algebraically dependent subset would make one root algebraic over the others. As $K$ is generated by the symmetric functions of the roots, $\operatorname{trdeg}_kK=n$, so $d_{n+1}=n$ and $h_{n+1}=0$.
\end{proof}

\begin{theorem}\label{thm:dominant}
For every $N\ge L^2+L$ the map $\Phi_N\colon\mathcal{C}_N\to\mathrm{Pol}_{N-1}$ is dominant.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:monotone} and Proposition~\ref{prop:defect-drop}, $h_n$ is non-increasing for $n\ge r$, and strictly decreasing while positive for $n\ge L^2+1$. Since $h_{L^2+1}\le r-1\le L-1$, we get $h_{L^2+L}=0$, and then $h_N=0$ for all $N\ge L^2+L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:witness}]
Let $N\ge L^2+L$ and $\ell\ne p$.

\emph{An open set of polynomials.} By Theorem~\ref{thm:dominant} and Chevalley's theorem, $\Phi_N(\mathcal{C}_N)$ contains a dense open subset $O\subseteq\mathrm{Pol}_{N-1}$. The ordered-roots map $\Gm^{N-1}\to\mathrm{Pol}_{N-1}$, $(\zeta_i)\mapsto\prod(Z-\zeta_i)$, is finite and surjective. So the preimage of $O$, with the diagonals $\{\zeta_i=\zeta_j\}$ and the hyperplanes $\{\zeta_i=1\}$ removed, is a nonempty open subset $O'$ of $\Gm^{N-1}$.

\emph{Choosing $\ell$-power eigenvalues.} The group $\mu_{\ell^\infty}\subseteq k^\times$ is infinite, so $\mu_{\ell^\infty}^{N-1}$ is Zariski dense in $\Gm^{N-1}$. Choose $\zeta\in O'\cap\mu_{\ell^\infty}^{N-1}$ and $X\in\mathcal{C}_N$ with $\Phi_N(X)=\prod(Z-\zeta_i)$.

\emph{Descent to a finite field.} Now $A=\rho_X(a)$ has the $N$ distinct eigenvalues $1,\zeta_1,\dots,\zeta_{N-1}$, all of $\ell$-power order. So it is diagonalizable and $A^{\ell^j}=I$ for some $j$. By Lemma~\ref{lem:foxnull}, $\iota(v)$ is Fox-null, and it is nonzero by Theorem~\ref{thm:periodic}. All the finitely many entries of the $X_g$ and of $\iota(v)$ lie in a finite field $\Fq$.
\end{proof}

\begin{remark}
For a representation over the prime field, the $\Fq$-module $\Fq^N$ restricts to an $\Fp F$-module of dimension $N[\Fq:\Fp]$, and $\Tr_{\Fq/\Fp}\circ v$ is a nonzero Fox-null $\Fp$-linear functional. Proposition~\ref{prop:witness-nonproj} works directly over $\Fq$.
\end{remark}

\section{Finite covers and small dimensions}\label{sec:remarks}

\begin{remark}[Homological form of a witness]
The witnesses of Theorem~\ref{thm:witness} can be read in the language of finite covers. Let $(q,\rho,v)$ be a $(p,\ell)$-witness, defined over $\Fp$ by restriction of scalars, let $Q=\rho(F)$ with quotient map $\pi\colon F\to Q$, regard $h\in Q$ as its matrix, and fix a column $\mathbf{m}$ with $v(\mathbf{m})\ne0$. For a row $w$ put
\[
\Theta(w)=\sum_{h\in Q}w\big(h^{-1}\mathbf{m}\big)\,h\in\Fp[Q].
\]
Then $\Theta(w\rho(g))=\Theta(w)\pi(g)$. The element $\theta=\Theta(v)$ has nonzero coefficient at $1$, satisfies $\theta\,\pi(D_g)=0$ for all $g$, and $\theta\,\pi(a)=\theta$. Writing $s=\pi(a)$ of order $m$, the coefficients of $\theta$ are constant on the orbits $\mathcal{O}=h\langle s\rangle$, say equal to $b_{\mathcal{O}}$. Then
\[
\sum_{\mathcal{O}}b_{\mathcal{O}}\,h_{\mathcal{O}}(1+s+\dots+s^{m-1})\big(\pi(D_g)\big)_g=0 .
\]
The vector multiplying $b_{\mathcal{O}}$ is the cellular $1$-chain of the elevation of $a$ at $h_{\mathcal{O}}$ in the covering graph with vertex set $Q$. So the elevations of $a$, all of the same $\ell$-power degree, satisfy a nontrivial $\Fp$-linear relation in homology.
\end{remark}

\subsection*{A five-letter example}
Take $a=y^{-1}xyx^{-2}$ and write $X=\rho(x)$, $Y=\rho(y)$, $A=\rho(a)$. The derivatives are
\[
    D_y=y^{-1}(x-1),\qquad D_x=y^{-1}-a(x+1).
\]
For a Fox-null row $v$ put $w=vY^{-1}$. Since $vA=v$, the two derivative equations read
\[
        wX=w,\qquad w=v(X+I),\qquad wY=v.
\]
In characteristic two, $w\ne0$ and $v,w$ are independent. Indeed, if $w$ were a multiple of $v$, the first equation would give $vX=v$, forcing $w=0$ by the second. In dimension two, $vX=v+w$ and $wX=w$ now give $X^2=I$ and $X\ne I$. Hence $A=Y^{-1}XY$ has order exactly two. This proves that a two-dimensional Fox-null representation cannot supply an odd-order witness here.

In dimension three the remaining two eigenvalues can vary independently. With $v,w$ the first two coordinate rows, take
\[
 X=\begin{pmatrix}-1&1&0\\0&1&0\\0&0&t\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&1&1\\1&0&0\\0&b&1\end{pmatrix}
 \qquad(t\ne0,\ b\ne1).
\]
The successive prefix rows are $v,w,w,v,w-v,v$, so these matrices preserve the Fox equations and realize the two-dimensional prefix space. Indeed the universal equations displayed above express every prefix in terms of $v,w$, and the displayed realization makes them independent. For $f_3(Z)=Z^2-sZ+d$, direct multiplication gives
\[
 d=-t^{-1},\qquad s=t-1+(t^{-2}-1)\frac{t+b}{1-b}.
\]
For generic $t$ the second expression is a nonconstant fractional linear function of $b$. Thus $(s,d)$ varies dominantly in every characteristic. In particular three dimensions suffice here for the distinct-root construction of Theorem~\ref{thm:witness}, even though the uniform bound gives $5^2+5=30$.

\subsection*{An exact check in rank two}
For cyclically reduced rank-two words of length at most ten, consider the hypotheses of Theorem~\ref{thm:witness} and suppose the two abelianized Fox derivatives have no common zero in $(\mathbb C^\times)^2$. In characteristics two and three the coefficient map is already dominant in dimension $r$ or $r+1$, where $r=\dim U$. Table~\ref{tab:finite} records exact finite-field certificates for a larger set of words. The entries count the dimension of the supplied certificate. They need not be the least possible dimensions.
\begin{table}[ht]
\centering
\caption{Short-word classes with a full-rank certificate.}\label{tab:finite}
\smallskip
\begin{tabular}{lrrr}
\hline
Field of the matrices & At $n=r$ & At $n=r+1$ & Total \\
\hline
$\mathbb F_{64}$ & 660 & 47 & 707 \\
$\mathbb F_{81}$ & 687 & 20 & 707 \\
\hline
\end{tabular}
\end{table}

Start with cyclically reduced words of lengths one to ten, remove proper powers and zero exponent-sum vectors, and identify cyclic rotations, word inversion, and signed permutations of the two generators. These symmetries preserve the dimension test. Rotating the word starts the prefix cycle at another vertex, reversing it traverses the same cycle backwards, and inverting a generator interchanges its prescribed domain and image. Word inversion replaces the spectrum by its reciprocal. There are 731 classes. Of these, 17 admit explicit Nielsen reductions to a basis letter. Seven further classes have the form $t^{-m}x^{-1}t^{\pm n}x$ with $\gcd(m,n)>1$. Both abelian Fox derivatives vanish at $x=1$ and $t$ a primitive $\gcd(m,n)$-th root, since each $t$-block runs a whole number of periods. The 707 certified classes cover all remaining possibilities. In particular they include the Baumslag--Gersten word $z^{-1}xzx^{-2}$, $z=y^{-1}xy$, for which $r=n=6$ in both characteristics.

Here is how to read a certificate. In the vector space on the formal prefix rows, impose the signed Fox sums and close the resulting relations under each prescribed partial generator map and its inverse. Each imposed relation holds in $U$. At stabilization the generator maps on the quotient are partial isomorphisms and extend to invertible maps on that quotient. The resulting Fox-null representation realizes its prefix vectors, so this finite calculation gives exactly $r$. The certificate specifies the row and both generator matrices. Their prefix orbit spans $r$ dimensions.

At this point evaluate the differential of the moving characteristic polynomial at $n-1$ distinct scalars different from $0,1$ and from the eigenvalues. These evaluations determine a variation of its $n-1$ coefficients by interpolation. If $p^j$ is the largest power of $p$ dividing all exponent sums, use the normalized determinant $\prod_g(\det X_g)^{e_g(a)/p^j}$ in place of its $p^j$-th power (up to the fixed sign of the constant coefficient). Passing back to the original coefficient space is a finite surjective map. Full differential rank for the normalized map therefore proves dominance of the original map. The supplementary files \texttt{points-2.txt}, \texttt{points-3.txt} and \texttt{verify.py} give the matrices and verify the calculation by exact field arithmetic. They play no role in the proof of the uniform bound.

\section*{On AI usage}
An OpenAI model produced the proof in the ``Exceptional primes'' section of the precursor manuscript \emph{Fox witnesses in free groups of finite rank}, with strategic guidance from the author. AI tools generated all Lean code associated with this work and carried out all direct computational checks reported in the paper. OpenAI's Codex also helped develop the matrix example in Section~\ref{sec:remarks}, checked references, revised the exposition, and made the final grammatical edits.

\end{document}